\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,textwidth=6.02in,textheight=8.80in,
            hcentering,top=1.12in,headheight=14pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Essential spectral gaps for convex cocompact hyperbolic surfaces with 2/5 < delta < 4/7},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Essential spectral gaps for convex cocompact hyperbolic surfaces},
  pdfkeywords={resonances, fractal uncertainty principle, Furstenberg sets}
}

\makeatletter
\def\ps@paper{%
  \def\@evenhead{\small\thepage\hfil\textit{Peiwei Wu and Qian Peng}\hfil\phantom{\thepage}}%
  \def\@oddhead{\small\phantom{\thepage}\hfil\textit{Essential spectral gaps for hyperbolic surfaces}\hfil\thepage}%
  \let\@evenfoot\@empty\let\@oddfoot\@empty}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb S^1}
\newcommand{\Bop}{\mathcal B_\chi}
\newcommand{\res}{\mathcal R_X}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\title{Essential spectral gaps for convex cocompact\\
hyperbolic surfaces with \(2/5<\delta<4/7\)}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
\relpenalty=10000 \binoppenalty=10000
For each \(\eps>0\), a convex cocompact hyperbolic surface whose
limit set has dimension \(2/5<\delta<4/7\) has only finitely many
resonances in \(\re s>(7\delta+2)/12+\eps\).
At \(\delta=1/2\) this gives every essential spectral gap
strictly below \(1/24\), improving the bound \(1/40\) of Cohen
and Dyatlov. We prove a fourth moment estimate for reciprocal
frequencies \(1/(a-b)\) in which the summation set for \(b\)
may depend on \(a\). A change of variables turns the level sets of
the pair sums into lines. Applying the estimate to a graph and its
transpose gives a fractal uncertainty principle for the hyperbolic
boundary operator. At frequency \(t\), restrict this operator on both
sides to the \(1/t\)-neighborhood of the limit set. If its cutoff is
nonzero at some pair of limit points, the mean of its fourth
Schatten moment over \(T\le t\le 2T\) is comparable to
\(T^{3\delta-2}\log T\).
\end{abstract}

\section{The resonance bound}\label{sec:result}

Let \(X=\Gamma\backslash\mathbb H^2\), where
\(\Gamma<\mathrm{PSL}_2(\R)\) is torsion-free, non-elementary and
convex cocompact. Write \(\Lambda\subset\T\) for its limit set and
\(\delta=\dim_{\mathrm H}\Lambda\). With the nonnegative convention for
the Laplacian, let \(\res\) be the poles of the meromorphic continuation
of \((\Delta_X-s(1-s))^{-1}\) from \(\re s>1\). Define
\begin{equation}\label{eq:edge}
 a_X=\lim_{T\to\infty}\sup\{\,\re s:s\in\res,\ \abs{\im s}\ge T\,\}.
\end{equation}
The supremum is nonincreasing in \(T\). We take \(\sup\varnothing=-\infty\).
Thus \(a_X\) records the rightmost real parts that persist at arbitrarily
large heights on a \emph{fixed} surface.

\begin{theorem}\label{thm:edge}
If \(2/5<\delta<4/7\), then
\begin{equation}\label{eq:main}
  a_X\le \frac{7\delta+2}{12},
  \qquad
  \delta-a_X\ge \frac{5\delta-2}{12}.
\end{equation}
More precisely, for every \(\eps>0\) only finitely many resonances
satisfy \(\re s>(7\delta+2)/12+\eps\).
\end{theorem}

At \(\delta=1/2\) we obtain \(a_X\le 11/24\). A sequence approaching
\(11/24\) from the right would be consistent with this bound.
In general the theorem does not give finiteness in
\(\re s\ge(7\delta+2)/12\) or even in the corresponding open half-plane.

\subsection{Gap conventions and prior work}

A gap of size \(\beta\) measured from \(1/2\) means that the half-plane
\(\re s>1/2-\beta\) contains only finitely many poles. Its supremal
size is \(1/2-a_X\), whereas the supremal gap measured from \(\delta\)
is \(\delta-a_X\). The two numbers agree at half dimension.
Jakobson and Naud~\cite[Conjecture~1.1]{JN} conjectured that
\(a_X=\delta/2\). Their definition by finite half-planes agrees
with \eqref{eq:edge} by discreteness and the upper bound on real
parts. At half dimension equality would require both the exclusion
of poles to the right of \(1/4+\eps\) at large heights and the
presence of poles to the right of \(1/4-\eps\) at arbitrarily large
heights, for every \(\eps>0\).

Naud~\cite{Naud} obtained a strip to the left of \(\delta\) for
\(\delta\le1/2\) by transfer operator estimates.
Dyatlov and Zahl~\cite{DZ} reduced the spectral problem to a fractal
uncertainty principle and used additive energy near half dimension.
Bourgain and Dyatlov proved an improvement over the line \(\re s=\delta\)
depending only on \(\delta\)~\cite{BDfourier}, and a positive gap
from \(1/2\) for every such surface with \(\delta<1\)~\cite{BD}.
Dyatlov and Jin~\cite{DJ} obtained quantitative gains over the volume
bound for regular sets by Dolgopyat's method. Those gains depend
on the regularity constants.

Cohen and Dyatlov~\cite[Theorem~1.1]{CD} obtain every
\(\beta<2/5-3\delta/4\) in the \(1/2\) convention.
Their statement concerns the Selberg zeta function, whose nonreal zeros
coincide with the nonreal resonances~\cite[\S 2]{JN}.
On \(2/5<\delta<8/15\), where their bound improves the classical
one, the difference between the two exponents is
\[
  \frac{4-7\delta}{12}-\left(\frac25-\frac{3\delta}{4}\right)
       =\frac{5\delta-2}{30}.
\]
At \(\delta=1/2\) the gain is \(1/60\). The new exponent stays
positive up to \(4/7\). A different comparison is provided by
Soares~\cite[Theorem~1.2]{So}, whose bound
\(a_X\le\delta-\delta\beta_{\mathrm F}/(4\delta+2\beta_{\mathrm F})\)
uses a Fourier decay exponent for nonlinear phases. At half dimension
that bound improves on \(11/24\) if \(\beta_{\mathrm F}>1/5\).

Cohen and Dyatlov treat general nonlinear phases. Their argument uses
the incidence theorem of O'Regan, Wu and Yi~\cite{OWY} to estimate an
unrestricted energy, then interpolates operator norms
\cite[Lemma~3.9 and Proposition~3.10]{CD}. For the logarithmic phase
we retain the pairs selected by \emph{both} local Fourier transforms.
The gain comes from controlling the energy after this selection.
The unrestricted power is the same in the common range.
Appendices~\ref{sec:nonlinear} and~\ref{sec:finite} treat their phase class and some degenerate phases.

\subsection{The boundary estimate}

For \(E\subset\T\) let \(E(w)\) be its closed chordal
\(w\)-neighborhood. For a smooth cutoff \(\chi\) supported off the
diagonal in \(\T\times\T\), put
\begin{equation}\label{eq:operator}
  \Bop(h)f(y)=(2\pi h)^{-1/2}
   \int_{\T}\abs{y-y'}^{2\ii/h}\chi(y,y')f(y')\dd y'.
\end{equation}
Here \(\abs{y-y'}\) is chordal distance and the integral uses arclength.
For a set \(E\) write \(N_k(E)\) for its covering number by intervals
or squares of side \(k\), using arcs on the circle. Counts on a fixed
half-open mesh are equivalent up to constants. Consider the upper bound
\begin{equation}\label{eq:upper}
 N_k(E\cap I)\le C_0(\ell/k)^d,\qquad
 h\le k\le\ell\le1,\quad |I|=\ell .
\end{equation}
Here and below the constants in a covering bound are uniform in \(h\).

\begin{theorem}\label{thm:fup}
Let \(2/5<d<4/7\) and put \(\beta(d)=(4-7d)/12\).
Suppose \(E,F\subset\T\) are closed sets satisfying \eqref{eq:upper}.
For \(0<h\le1\), \(h\le w_1,w_2\le\sqrt h\) and every \(\eps>0\),
\begin{equation}\label{eq:fup}
 \big\|\ind_{E(w_1)}\Bop(h)\ind_{F(w_2)}\big\|_{2\to2}
 \lesssim_{\eps,d,C_0,\chi} h^{\beta(d)-\eps}
          \left(\frac{w_1w_2}{h^2}\right)^{(1-d)/3}.
\end{equation}
The sets may vary with \(h\). Only \(k\ge w_1\) for \(E\) and \(k\ge w_2\) for \(F\) are needed.
\end{theorem}

A nonempty closed set is \(d\)-regular if it supports a measure
\(\mu\) with \(\mu(B(y,t))\asymp t^d\) at every point of the set for
\(0<t\le1\). Such a set satisfies \eqref{eq:upper} at all scales.
Indeed, disjoint balls of radius \(k/3\) about a maximal \(k\)-separated
subset of \(E\cap I\) each have mass \(\gtrsim k^d\), while their
union has mass \(O(\ell^d)\).

\begin{proof}[Deduction of Theorem~\ref{thm:edge}]
The limit set is \(\delta\)-regular by Patterson--Sullivan theory
\cite[Theorem~7]{Sul}, \cite[\S 1.3]{DZ}. Given \(\eps>0\), choose
\(1/2<\rho<1\) with \(2(1-\rho)(1-\delta)/3<\eps/2\).
Apply \eqref{eq:fup} with loss \(\eps/2\),
\(E=F=\Lambda\) and \(w_1=w_2=Ch^\rho\).
For each fixed \(C>0\) these widths are admissible for small \(h\).
Increasing the constant on the remaining compact range gives
\[
 \big\|\ind_{\Lambda(Ch^\rho)}\Bop(h)\ind_{\Lambda(Ch^\rho)}\big\|_{2\to2}
 \lesssim_{\eps,C,\chi,X}h^{\beta(\delta)-\eps}.
\]
The choice of \(\rho\) is independent of \(C,\chi\).
Since \(\beta(\delta)>0\), this is precisely the hypothesis in
Dyatlov and Zahl~\cite[Definition~1.1 and Theorem~3]{DZ}.
With \(s=1/2-\ii\lambda\) one has \(s(1-s)=1/4+\lambda^2\)
and \(\re s=1/2+\im\lambda\). Their conclusion gives finiteness
in \(\im\lambda>-\beta(\delta)+\eps\) for every \(\eps>0\).
Thus \(a_X\le1/2-\beta(\delta)=(7\delta+2)/12\).
\end{proof}

The same application of \cite[Theorem~3, (1.3)]{DZ} gives, for
\(\psi\in C^\infty_c(X)\) and \(\im\lambda\in[-\beta(\delta)+\eps,1]\),
\[
 \big\|\psi(\Delta_X-1/4-\lambda^2)^{-1}\psi\big\|_{2\to2}
 \lesssim_{\eps,\psi,X}|\lambda|^{-1-2\min(0,\im\lambda)+\eps}
 \quad\text{for sufficiently large }|\lambda|.
\]

\subsection{Where the exponent comes from}

Take \(2/5<d<4/7\) and first consider \(w_1=w_2=h\).
In a real boundary coordinate the relevant phase is \(2\log\abs{x-x'}\).
On intervals of length \(r\asymp\sqrt h\) its linear terms give the
reciprocal frequencies \(1/(a-b)\) and \(1/(b-a)\) at the two centers.
Large values of the two resulting Fourier transforms select a graph
of pairs \((a,b)\). Its rows can vary freely, even at nearby centers.

Section~\ref{sec:lines} estimates the number of lines determined by
weighted points with a prescribed number of directions at each point.
Section~\ref{sec:reciprocal} uses this estimate to bound the fourth
moment on the selected rows. The moment gives \(r^{3d/2}\) up to small
losses, and the density in the rescaled intervals costs \(r^{d-1}\).
The remaining exponent is
\begin{equation}\label{eq:kappa}
 \kappa=\frac{5d}{2}-1>0.
\end{equation}
Using the graph and its transpose in Section~\ref{sec:graph} gives
\(r^{\kappa/3}\). Section~\ref{sec:operator} converts this factor to
\(h^{\kappa/6}\), which adds to the volume exponent \(1/2-d\).
Section~\ref{sec:limits} distinguishes the loss in this argument
from a logarithmic obstruction at the conjectural exponent.

Implicit constants may depend on the dimensions, fixed bounded sets
and constants in the hypotheses. The notation \(A\lesssim_\eta B\)
allows dependence on \(\eta>0\). We take \(0<r\le1\) dyadic and use
half-open grids. Changing the mesh by a fixed factor changes counts by
at most a fixed factor.

\section{A weighted incidence estimate for lines}\label{sec:lines}

For this section and Section~\ref{sec:reciprocal} let \(0<d<1\).
Set
\[
       \tau=\min\{d,1-d/2\},\qquad
       \alpha=\tau+d/2=\min\{3d/2,1\}.
\]
The choice of \(\tau\) ensures \(d\le\min(2\tau,2-2\tau)\).
Write \(p=(z,v)\) for a point and \((\theta,e)\) for the line
\(v=\theta z+e\). We consider a finite family and allow repeated point locations, with separate
labels and weights \(w_p\ge0\). All point locations and slopes
lie in fixed bounded sets. Write \(W=\sum_p w_p\). A \emph{flag}
consists of a point label and one of its chosen directions, and has
weight \(w_p\). We use balls in the maximum norm.

\begin{proposition}\label{prop:incidence}
Fix a compact interval of slopes. Assume that for every slope \(\theta\)
in this interval, every \(p_0,e\) and \(r\le k\le \ell\le1\),
\begin{equation}\label{eq:band}
 \sum_{\substack{p\in B(p_0,\ell)\\\abs{v-\theta z-e}\le k}}w_p
    \le C\ell^\tau k^\tau .
\end{equation}
At each \(p\) choose \(M\ge1\) slopes in the given range,
in distinct mesh \(r\) intervals. Suppose that for \(r\le\ell\le1\) each interval
of length \(\ell\) meets at most \(C(\ell/r)^d\) chosen intervals
at \(p\). For
\[
 \mathcal U=\{(\theta,v-\theta z):\theta\text{ chosen at }p\}
\]
and every \(\eta>0\) we have
\begin{equation}\label{eq:incidence}
  N_r(\mathcal U)\gtrsim_\eta r^{-\tau+\eta} W M^{3/2}.
\end{equation}
\end{proposition}

For equal weights \(r^{2\tau}\) this has the scale of the
rectangular incidence estimates of Demeter and O'Regan
\cite[Theorem~1.5]{DO}, \cite[Theorem~2.3]{DOthree}.
Here we need the band bound only for the indicated slopes, and the
weights need not be comparable. We give a direct reduction to the
planar two-ends theorem of Wang and Wu~\cite{WW}.
For the selection of a short interval compare
\cite[Lemma~4.7]{DO} and \cite[Lemma~4.10]{OWY}.
Appendix~\ref{sec:alternative} gives another proof using only
the discretized Furstenberg theorem of Ren and Wang~\cite{RW}.

\subsection{From weights to separated points}

\begin{lemma}\label{lem:round}
Let a finite family of labels in a bounded box have nonnegative
weights of total mass \(W\). Suppose each ball of radius
\(u\le t\le1\) has mass at most \(Kt^{2\tau}\), where \(u\) is
dyadic and \(K>0\). One can select \(\gtrsim W/(Ku^{2\tau})\)
labels with \(u\)-separated positions, of which \(O((t/u)^{2\tau})\)
lie in each such ball.
\end{lemma}

\begin{proof}
Divide the weights by \(Ku^{2\tau}\). Order the labels recursively
by dyadic squares from scale one down to \(u\), so that the labels
in each square are consecutive. Partition a half-open interval starting at zero into consecutive
half-open subintervals of these normalized lengths. Keep each label
whose subinterval contains an integer. A mesh
\(u\) square has normalized mass at most one, so each label accounts
for at most one integer. In any dyadic square of side \(t\) the count
is at most its normalized mass plus one. Covering balls by boundedly
many comparable squares gives the stated upper bound. A greedy
\(u\)-separated selection now costs only a bounded factor.
\end{proof}

\subsection{One interval per label}

\begin{proof}[Proof of Proposition~\ref{prop:incidence}]
Discard zero-weight labels and assume \(W>0\). Choose \(0<\zeta<1\) and \(0<\gamma<1\) small.
At each point \(p\), write \(m_p(I)\) for the number of chosen slopes
in \(I\). Maximize \(m_p(I)/|I|^\zeta\) over dyadic slope intervals
of lengths between \(r\) and one. Retain a maximizing interval \(I\)
and all its slopes. Writing \(R=|I|\), \(m_p=m_p(I)\), we have
\begin{equation}\label{eq:choose}
 m_p\gtrsim MR^\zeta,\qquad
 m_p(J)\lesssim m_p(|J|/R)^\zeta\quad(r\le |J|\le R)
\end{equation}
by the bounded number of unit roots and dyadic covering. The second
bound controls a \emph{fraction} even if the original slopes were
concentrated. Fix a length \(R\) accounting for at least a constant
times \(W/\log(2/r)\) in point mass and put \(u=r/R\).

For each selected \(I\) fix one \(\theta_I\) in \(I\) in the allowed
range, common to all its labels. Group the labels according to \(I\)
and the mesh \(R\) interval \([b_D,b_D+R)\) containing \(v-\theta_I z\).
In such a group \(D\) of mass \(W_D\) use the coordinates
\begin{equation}\label{eq:local}
 v_D=(v-\theta_I z-b_D)/R,\qquad
 x=(\theta-\theta_I)/R,\qquad y=(e-b_D)/R .
\end{equation}
Each retained parameter point now lies on the dual line \(y=v_D-zx\).
A ball of radius \(u\le t\le1\) in \((z,v_D)\) pulls back to a ball
of radius \(O(t)\) intersected with a band of width \(Rt\).
Since \(Rt\ge r\), \eqref{eq:band} bounds its mass by
\(O(R^\tau t^{2\tau})\), using a bounded cover by balls of radius \(t\).
Lemma~\ref{lem:round} thus supplies
\[
 n_D\gtrsim W_D R^{-\tau}u^{-2\tau}
\]
separated lines whose parameters satisfy the Katz--Tao counting
bound of exponent \(2\tau\) at mesh \(u\).

On each selected line take as shading \(Y_p\) the union of \(u\)-balls
about its \(m_p\) retained points. A fixed similarity puts the bounded
configuration inside the unit disk, changing all scales by fixed factors.
We may thin the lines by a bounded factor to maintain separation.
The centers have bounded multiplicity in a mesh interval in \(x\),
so \(|Y_p|\asymp m_pu^2\). On an interval of length \(u\le t\le1\)
the original absolute count is \(O((t/u)^d)\).
Thus the shading satisfies the Katz--Tao bound with exponent
\(\min(2\tau,2-2\tau)\). By \eqref{eq:choose}, any tube of length
\(u^\gamma\) and width \(u\) meets at most an \(O(u^{\gamma\zeta})\)
fraction of its area, by projecting onto \(x\) and enlarging by \(O(u)\).
This gives the two-ends condition with parameters
\(\gamma,\gamma\zeta/2\) for small \(u\).

Put \(m=\min_p m_p\) on these lines. With line exponent \(2\tau\)
and a common lower density \(c m u\) for small fixed \(c>0\), Wang and
Wu~\cite{WW} (\href{https://arxiv.org/html/2509.21869v3}{Corollary~1.6})
give, for any \(\nu>0\),
\[
 \left|\bigcup_p Y_p\right|
 \gtrsim_{\nu,\gamma,\zeta}
 u^{\nu+\tau\gamma}(m u)^{1/2}u^{(2\tau-1)/2}\sum_p |Y_p|.
\]
All area and covering comparisons here allow fixed rescalings.
Dividing by \(u^2\) and undoing \eqref{eq:local} gives at least
\[
 c_{\nu,\gamma,\zeta}\, u^{\nu+\tau\gamma+\tau} n_D m^{3/2}
 \gtrsim_{\nu,\gamma,\zeta}
 W_D r^{-\tau} M^{3/2} u^{\nu+\tau\gamma} R^{3\zeta/2}
\]
mesh \(r\) output cells. For \(u\) bounded below the same bound
follows from one output cell, since \(W_D\lesssim R^\tau\) and
\(MR^\zeta\lesssim m_p\lesssim u^{-d}\).

An output cell meets only boundedly many groups. The slope specifies
\(I\) and \(|e-(v-\theta_I z)|\lesssim R\). Summing over \(D\)
and choosing \(\nu+\tau\gamma+3\zeta/2<\eta\) absorbs the logarithm
and proves \eqref{eq:incidence}.
\end{proof}

\section{Reciprocal sums with a varying summation set}\label{sec:reciprocal}

Let \(A,B\) be finite \(r\)-separated subsets of disjoint bounded
intervals \(I_A,I_B\). Write \(\sigma=\operatorname{dist}(I_A,I_B)>0\)
and assume their lengths are at most \(\min(1,\sigma/100)\).
Give \(A,B\) subprobability measures \(\mu_A,\mu_B\) with point weights
\(w_a,w_b\lesssim r^d\). For \(E=A,B\) and intervals \(I\) of
length \(\ell\) we assume
\begin{equation}\label{eq:cover}
 N_k(E\cap I)\lesssim(\ell/k)^d,\qquad r\le k\le\ell\le1 .
\end{equation}
In particular \(\mu_E(I)\lesssim\ell^d\) for \(r\le\ell\le1\).
All constants in this section may depend on the two fixed intervals.

For a pin \(a\in A\) put
\[
 \phi_a(b)=\frac1{a-b},\qquad F_a(b,c)=\phi_a(b)+\phi_a(c).
\]
Fix \(Y\subset B\) and a graph \(H\subset A\times Y\). Denote its
rows by \(H_a\) and write
\[
 y=\mu_B(Y),\quad q_a=\mu_B(H_a),\quad
 p=\int q_a\dd\mu_A(a),\quad Q=\int q_a^2\dd\mu_A(a).
\]

\begin{proposition}[Restricted reciprocal energy]\label{prop:energy}
For \(0<d<1\), fixed \(C_0>0\) and every \(\eta>0\), with
\(\alpha=\min(3d/2,1)\),
\begin{equation}\label{eq:energy}
 \mathcal E(H):=
 \int \int_{H_a^4}
 \ind_{\{\abs{F_a(b,c)-F_a(b',c')}\le C_0r\}}
 \dd\mu_B^{\otimes4}\dd\mu_A(a)
 \ \lesssim_\eta\ r^{\alpha-\eta}\sqrt{yQ}.
\end{equation}
\end{proposition}

For \(d\ge2/3\) the power \(1\) is best possible for probability
weights on the full graph. A probability in a bounded interval assigns
masses with square sum \(\gtrsim r\) to bins of width \(C_0r\).
For smaller \(d\) we need the estimate also on sparse graphs.

The two factors under the square root play different roles. The mass
\(y\) controls the supply of pairs in the plane, while \(Q\) counts
pairs actually selected at the same pin. We make no assumption on
the intersection of \(H_a\) and \(H_{a'}\) when \(a,a'\) are close.

\subsection{Separation and the line coordinates}

If \(p=0\), then \(q_a=0\) almost everywhere and \eqref{eq:energy}
is immediate. Henceforth \(p,y,Q>0\). For fixed \(a\), the two
reciprocals have the same sign, and \(\abs{F_a}\) is bounded above
and away from zero. We may therefore use the uniformly bi-Lipschitz
change of output variable
\begin{equation}\label{eq:harmonic}
  m=m_a(b,c)=a-\frac{2}{F_a(b,c)}
   =v_0+\frac{(b-c)^2}{4(a-v_0)},\qquad v_0=\frac{b+c}{2}.
\end{equation}
It suffices to bound the average sum of squares of the masses in
mesh \(r\) bins of \(m\). Indeed a near equality in \eqref{eq:energy}
involves only boundedly many neighboring bins, and twice a product
is at most the sum of the squares.

Separate the pairs with \(\abs{b-c}<r\) and split the rest into
dyadic pieces \(D\le\abs{b-c}<2D\), \(r\le D\le1\).
Cauchy--Schwarz in this decomposition costs \(O(\log(2/r))\).
On the first piece both entries are within \(O(r)\) of \(m\), so each
bin has mass \(O(r^{2d})\). The sum of its bin masses is at most
\(q_a^2\). After averaging, the contribution before the logarithm is
\(O(r^{2d}Q)\), which suffices since \(Q\le y^2\le y\).

Fix \(D\) for the rest of the proof. Partition the range of \(v_0\) into intervals
of length \(D\) with centers \(o\). We call each such interval a
patch. Since \(\abs{m-v_0}\lesssim D^2\), any enlarged \(m\)-bin of
width \(O(r)\) involves only boundedly many patches. Within a patch set
\begin{equation}\label{eq:parameters}
 \begin{aligned}
 v&=v_0-o,& z&=\frac{(b-o)(c-o)}D,\\
 \theta&=\frac{D}{a+m-2o},&
 e&=\frac{(a-o)(m-o)}{a+m-2o}.
 \end{aligned}
\end{equation}
Expanding \((a-v_0)(m-v_0)=(b-c)^2/4\) gives
\begin{equation}\label{eq:exactline}
                (a+m-2o)v=Dz+(a-o)(m-o),\qquad v=\theta z+e .
\end{equation}

\begin{lemma}\label{lem:coordinates}
In each patch the points \((z,v)\) of the ordered pairs, with weights
\(w_bw_c\), obey \eqref{eq:band} uniformly in \(D\) for all
\(\abs{\theta}\le 1/8\). This slope range contains the slopes
in~\eqref{eq:parameters}.
\end{lemma}

\begin{proof}
We have \(\abs v\le D/2\), \(\abs{b-o},\abs{c-o}\le3D/2\) and
\(D\le\sigma/100\). Consequently \(\abs{a+m-2o}\ge\sigma/2\) and
\(\abs{\theta}\le 2D/\sigma\). On either ordering of \(b,c\) the pair
map is uniformly bi-Lipschitz. For the inverse use
\[
 \frac{\abs{b-c}}2=\sqrt{v^2-Dz}\asymp D .
\]
For two points the difference of the radicands is
\(O(D(\abs{\Delta v}+\abs{\Delta z}))\), and the sum of the square
roots is at least \(D\). The forward bound follows from the sizes
of \(b-o,c-o\).

A ball of radius \(\ell\) therefore confines \(c\) to an interval
of length \(O(\ell)\) on each ordering. At fixed \(c,\theta\),
\[
  \partial_b(v-\theta z)=\frac12-\theta\,\frac{c-o}{D}
        \ge\frac{5}{16}.
\]
The band condition confines \(b\) to length \(O(k)\). The two
interval mass bounds give \(O(\ell^d k^d)\), which implies
\eqref{eq:band} since \(\tau\le d\).
\end{proof}

\subsection{Grouping the pins}

Partition \(A\) into intervals \(I_i\) of length \(r/D\), retaining
one \(a_i\in A\cap I_i\) in each occupied interval. The line slope changes at speed comparable to \(D\), so this
is the pin scale at which one mesh step in slope becomes visible.
We will use \(\mu_A(I_i)\lesssim(r/D)^d\). For a fixed pair, \eqref{eq:harmonic}
and \eqref{eq:parameters} give
\begin{equation}\label{eq:pin}
 \partial_a m=-\frac{(b-c)^2}{4(a-v_0)^2},\qquad
 \frac{\mathrm d\theta}{\mathrm da}
       =-\frac{D(1+\partial_a m)}{(a+m-2o)^2}.
\end{equation}
Thus \(\abs{\partial_a m}\lesssim D^2\) and
\(\abs{\mathrm d\theta/\mathrm da}\asymp D\), since
\(1+\partial_a m\) is bounded away from zero. Replacing \(a\)
by \(a_i\) moves \(m\) by \(O(rD)\).

For a fixed pair the inverse image of a slope interval of length
\(\ell\ge r\) has length \(O(\ell/D)\). By \eqref{eq:cover} at
mesh \(r/D\), the number of representatives there is
\(O((\ell/r)^d)\). For lengths exceeding one, cover the fixed pin
interval instead. In particular the mesh \(r\) slope intervals
have bounded repetition. In the other direction, fixing \(a_i\)
and a bin of width \(O(r)\) for \(m\) determines only boundedly many
mesh \(r\) cells of \((\theta,e)\) per patch. This follows from the
bounded \(m\)-derivatives in \eqref{eq:parameters}, with \(a_i\) held
fixed, and the patch count after \eqref{eq:harmonic} is bounded too.

\subsection{Counting the bins of large mass}\label{sec:bins}

Let \(J_j\) be mesh \(r\) output intervals. Write \(h_{aj}\) for
the \(\mu_B^{\otimes2}\)-mass of pairs in \(H_a^2\) in the fixed
\(D\)-piece with \(m_a\in J_j\). Define \(g_{ij}\) using \emph{all}
pairs in \(Y^2\) in the same piece with \(m_{a_i}\) in a fixed
\(O(r)\) enlargement of \(J_j\). Take the enlargement large enough
that \(h_{aj}\le g_{ij}\) whenever \(a\in I_i\). For a dyadic
\(G>0\) let
\begin{equation}\label{eq:Z}
 U=\{(i,j):G\le g_{ij}<2G\},\qquad
 Z=(r/D)^d\sum_{(i,j)\in U}g_{ij}\asymp(r/D)^d G\abs U .
\end{equation}

\begin{lemma}\label{lem:heavy}
For every nonempty such level and \(\eta>0\),
\begin{equation}\label{eq:heavy}
  \abs U\gtrsim_\eta r^{-\alpha+\eta}(D/r)^d Z^{3/2}y^{-1/2},
  \qquad G\sqrt Z\lesssim_\eta r^{\alpha-\eta}\sqrt y .
\end{equation}
\end{lemma}

\begin{proof}
Use a point \((z,v)\) of weight \(w_bw_c\) for each available pair.
Each occurrence of that pair in a cell of \(U\) supplies the direction
at \(a_i\). At a fixed pair only boundedly many \(i\)'s give the same
mesh direction, and for fixed \(i\) only boundedly many enlarged
bins contain its output. Keeping one occurrence per mesh direction
leaves flag weight comparable to \((D/r)^d Z\).

There are \(O(r^{-1})\) possible directions per pair. Choose a common
dyadic degree range \([M,2M)\), losing \(O(\log(2/r))\), and keep
exactly \(M\) flags per retained point. With \(W'\) the retained point
mass we have
\[
 W'M\gtrsim\frac{(D/r)^d Z}{\log(2/r)},\qquad
 W'\le \sum_{b\in Y} w_b\mu_B([b-2D,b+2D])\lesssim yD^d .
\]
It follows that \(M\gtrsim Z/(yr^d\log(2/r))\).
The factor \(D^d\) in the supply of pairs cancels the same
factor in the count of pin intervals.

Apply Proposition~\ref{prop:incidence} on each patch with loss
\(\eta/2\), using Lemma~\ref{lem:coordinates} and \eqref{eq:pin}.
Summing the resulting line counts costs bounded multiplicity per
\((i,j)\) by the preceding subsection. Consequently
\[
 \abs U\gtrsim_\eta r^{-\tau+\eta/2}(W'M)M^{1/2}
 \gtrsim_\eta
 \frac{r^{-\alpha+\eta/2}(D/r)^d Z^{3/2}}{\sqrt y\,\log(2/r)^{3/2}} .
\]
Absorb the logarithm and use \eqref{eq:Z}, with \(Z>0\), to obtain
both statements of \eqref{eq:heavy}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:energy}]
For a fixed level the average selected pair mass is bounded by \(Q\)
since the \(J_j\) are disjoint. It is also bounded by
\(\sum_U\mu_A(I_i)g_{ij}\lesssim Z\). The latter estimate uses only
the upper bound on the pin group masses. In particular \(Z\) may
exceed \(Q\). Since \(h_{aj}\le2G\) on this level, its contribution
to the average square sum is
\[
 \sum_{(i,j)\in U}\int_{I_i} h_{aj}^2\dd\mu_A(a)
 \lesssim G\min(Q,Z)
 \lesssim \min\{GQ,P^2/G\},\qquad
 P=C_\eta r^{\alpha-\eta}\sqrt y ,
\]
by \eqref{eq:heavy}. Sum \(GQ\) over dyadic \(G\le P/\sqrt Q\)
and \(P^2/G\) over the larger levels. Both geometric sums are
\(O(P\sqrt Q)\), without a lower cutoff on positive weights.
Using a smaller initial loss absorbs the sum over \(D\) and the
Cauchy--Schwarz logarithm. The near-diagonal estimate then finishes
\eqref{eq:energy}.
\end{proof}

\section{A fourth moment on the graph and its transpose}\label{sec:graph}

From now on \(2/5<d<4/7\), so that \(\alpha=3d/2\).
The parameters \(L_1,L_2\ge r/2\) will keep track of the two
neighborhood widths. For each \(a\in A\) let \(\nu_a\) be a probability measure supported
in a fixed bounded interval, with Lebesgue density at most
\(C L_1 r^{d-1}\). Let \(\norm{f_a}_{L^2(\nu_a)}\le1\) and set
\begin{equation}\label{eq:transforms}
 P_{ab}=\left|\int e^{\ii c_0\phi_a(b)u/r}f_a(u)\dd\nu_a(u)\right|,
 \qquad 0<c_*\le\abs{c_0}\le C_* .
\end{equation}
Define \(P'_{ba}\) by interchanging \(A,B\) and using an independent
family \(\nu'_b,f'_b\) with \(L_2\) in place of \(L_1\). The frequency
factor \(c_0\) is real and common to the integrals. Both transforms
are in \([0,1]\) by Cauchy--Schwarz.

\begin{lemma}[Restricted reciprocal moment]\label{lem:graph}
Let \(X_0\subset A\), \(Y\subset B\) and \(H\subset X_0\times Y\).
Write \(x=\mu_A(X_0)\), \(y=\mu_B(Y)\) and
\(p=(\mu_A\otimes\mu_B)(H)\). Suppose
\begin{equation}\label{eq:thresholds}
 0\le\lambda,\lambda'\le1,\qquad
 P_{ab}\ge\lambda,\quad P'_{ba}\ge\lambda'
 \quad\text{for every }(a,b)\in H .
\end{equation}
Then for every \(\eta>0\), with \(\kappa=5d/2-1\),
\begin{equation}\label{eq:graph}
 \lambda\lambda' p\le (\lambda\lambda')^{2/3}p
          \lesssim_\eta (L_1 L_2)^{1/6}r^{\kappa/3-\eta}\sqrt{xy}.
\end{equation}
\end{lemma}

\begin{proof}
If \(p=0\), \(\lambda=0\) or \(\lambda'=0\), both expressions on the
left of \eqref{eq:graph} vanish. We may therefore assume
\(p,\lambda,\lambda'>0\). In particular \(x,y,Q\) and
\(V=\int q_a^4\dd\mu_A(a)\) are positive, where \(q_a,Q\) are as
in Section~\ref{sec:reciprocal}.

For each row choose \(\abs{\alpha_{ab}}=1\) to align the complex
integrals in~\eqref{eq:transforms} and put
\[
   S_a(u)=\sum_{b\in H_a} w_b\alpha_{ab}
                      e^{\ii c_0\phi_a(b)u/r}.
\]
By the threshold assumption and Cauchy--Schwarz,
\[
 \lambda q_a\le \int_{H_a} P_{ab}\dd\mu_B(b)
 =\left|\int S_a f_a\dd\nu_a\right|
 \le\norm{S_a}_{L^2(\nu_a)}\le\norm{S_a}_{L^4(\nu_a)} .
\]
The last step uses \(\nu_a(\R)=1\). Take an integrable nonnegative
function \(g\) with compactly supported Fourier transform and
\(g\ge1\) on the common support interval. For example, a suitable
multiple of \((\sin(cu)/(cu))^2\) works for small fixed \(c>0\), with the continuous value at zero. Hence
\[
   \lambda^4 q_a^4
         \lesssim L_1 r^{d-1}\int_{\R} g(u)\abs{S_a(u)}^4\dd u .
\]
In the expansion of the integral, the Fourier support of \(g\) forces
\(\abs{F_a(b,c)-F_a(b',c')}\le C_0r\), with \(C_0\) uniform since
\(\abs{c_0}\ge c_*\). Bound the surviving values of \(\widehat g\) by
\(\norm g_1\) and the phases by one. Average over \(a\) and apply
Proposition~\ref{prop:energy} to obtain
\begin{equation}\label{eq:fourth}
 \lambda^4 V\lesssim L_1 r^{d-1}\mathcal E(H)
       \lesssim_\eta L_1 r^{\kappa-\eta}\sqrt{yQ}.
\end{equation}

Cauchy--Schwarz and H\"older on \(X_0\) give \(Q^2\le xV\) and
\(p^4\le x^3V\), respectively. Thus
\[
 \lambda^4 p^3 x^{-9/4}\le \lambda^4 V^{3/4}
       \lesssim_\eta L_1 r^{\kappa-\eta} y^{1/2}x^{1/4}.
\]
Applying the argument to the transposed graph preserves \(p\) and gives the two bounds
\begin{equation}\label{eq:symmetric}
 \begin{aligned}
   \lambda^4 p^3&\lesssim_\eta L_1 r^{\kappa-\eta}x^{5/2}y^{1/2},\\
   (\lambda')^4 p^3&\lesssim_\eta L_2 r^{\kappa-\eta}y^{5/2}x^{1/2}.
 \end{aligned}
\end{equation}
Multiplying gives \((\lambda\lambda')^4p^6\lesssim_\eta
L_1L_2 r^{2\kappa-2\eta}(xy)^3\). Taking a sixth root proves the second
inequality of \eqref{eq:graph}, even with loss \(\eta/3\). The
first follows from \(0\le\lambda\lambda'\le1\).
\end{proof}

\begin{corollary}\label{cor:bilinear}
For \(U,V_1\ge0\) with \(\norm U_{L^2(\mu_A)},\norm{V_1}_{L^2(\mu_B)}\le1\),
\begin{equation}\label{eq:bilinear}
  \int U(a)V_1(b)P_{ab}P'_{ba}\dd\mu_A(a)\dd\mu_B(b)
     \lesssim_\eta (L_1L_2)^{1/6}r^{\kappa/3-\eta}\quad(\eta>0).
\end{equation}
\end{corollary}

\begin{proof}
The part where either transform is below \(r^{10}\) contributes
\(O(r^{10})\), since the two weights have \(L^1\) norms at most one.
This is admissible since \(L_j\ge r/2\).
Each weight also has \(L^1\) mass at most \(2r^{10}\) outside
\([r^{10},r^{-10}]\), by its second moment. Decompose the remaining
ranges of the four factors into dyadic levels. If \(U,V_1\) have
levels \([u,2u),[v,2v)\) on sets of masses \(x,y\), then
\(u\sqrt{x},v\sqrt{y}\le1\). Restrict their product set to the
graph on which \(P,P'\) lie in levels starting at
\(\lambda,\lambda'\). Its integral is at most \(16uv\lambda\lambda'p\).
The factor \(\sqrt{xy}\) in Lemma~\ref{lem:graph} cancels the cost
of \(uv\). Use loss \(\eta/2\) there and sum the
\(O(\log^4(2/r))\) choices.
\end{proof}

\section{The hyperbolic boundary operator}\label{sec:operator}

We prove Theorem~\ref{thm:fup} for sufficiently small \(h\).
For larger \(h\) the Hilbert--Schmidt bound suffices. Choose \(r\)
dyadic with \(\sqrt h\le r<2\sqrt h\). Thus \(r^2\asymp h\)
and \(h\le w_i\le r\) for \(i=1,2\).

\subsection{Charts, nets and measures}

By a finite partition of the support of \(\chi\) we can work with
two separated small arcs in a common stereographic chart. In the
coordinates \(x,x'\) the squared chordal distance is
\[
 \abs{y-y'}^2=\frac{4(x-x')^2}{(1+x^2)(1+(x')^2)} .
\]
After unitary multiplication on the two sides and absorption of
smooth Jacobian factors into the amplitude, the kernel is
\[
 (2\pi h)^{-1/2} e^{\ii\Psi(x,x')/h} b_0(x,x'),
 \qquad \Psi(x,x')=2\log\abs{x-x'} .
\]
On these patches the coordinates are uniformly bi-Lipschitz.
The images of the neighborhoods are contained in constant multiples of
the corresponding coordinate neighborhoods. Choose the arcs so that
slightly larger coordinate intervals still satisfy the separation
condition of Section~\ref{sec:reciprocal}. The support projections
are compactly inside the enlarged intervals. All nearby points used
in the covers therefore stay in the chart.

In the enlarged intervals take maximal \(r\)-separated nets \(A,B\)
in the images of \(E,F\), respectively. If either is empty the term
vanishes for small \(h\). Condition \eqref{eq:upper} gives
\eqref{eq:cover} for both nets. Fixed changes of mesh or interval
length cost bounded factors even at the smallest mesh, by subdivision.
In particular each net has \(O(r^{-d})\) points. Assign weight
\(w_a=w_b=c r^d\) to every center, taking \(c>0\) small enough
to obtain subprobabilities. This choice avoids any lower bound on
the number of centers in a patch.

Assign points of the restricted output and input patches to nearest
centers, breaking ties measurably, and call the cells \(E_a,F_b\).
Their radii are \(O(r)\). Apply \eqref{eq:upper} inside an \(O(r)\)
interval about \(a\) at mesh \(w_1\). Enlarging the covering intervals
by \(O(w_1)\) covers \(E_a\). The corresponding estimates are
\[
 |E_a|\lesssim r^d w_1^{1-d},\qquad |F_b|\lesssim r^d w_2^{1-d}.
\]
Set \(m_i=C_1 w_i^{1-d}\), with \(C_1\) large enough that these
lengths are at most \(m_1w_a,m_2w_b\), respectively.

Push \(\ind_{E_a}\dd x/(m_1 w_a)\) forward by \(u=(x-a)/r\).
The resulting subprobability is supported on a fixed bounded interval
and has density at most
\begin{equation}\label{eq:density}
 \frac{r}{m_1 w_a}\lesssim (r/w_1)^{1-d}
 \asymp L_1 r^{d-1},\qquad L_i=(h/w_i)^{1-d}.
\end{equation}
Here \(r/2\le L_i\le1\) and \(L_i r^{d-1}\gtrsim1\).
Make the measure a probability \(\nu_a\) by distributing the missing
mass uniformly on a disjoint fixed unit interval. Extend test functions
by zero there. Use \(F_b\), \(m_2\) and \(v=(x'-b)/r\) to define
\(\nu'_b\) in the same way.

For a unit \(L^2\) output test \(f\), put
\(F_a(u)=\sqrt{m_1}\,\overline{f(a+ru)}\) on the rescaled cell and
zero elsewhere. Then
\begin{equation}\label{eq:norm}
  \sum_a w_a\norm{F_a}_{L^2(\nu_a)}^2
    =\sum_a\int_{E_a}\abs{f(x)}^2\dd x\le1 .
\end{equation}
Equality holds if the unit test is supported on the assigned cells.
Write \(F_a=U(a)f_a\), with \(U(a)=\norm{F_a}_{L^2(\nu_a)}\) and
\(f_a\) a unit vector for \(U(a)>0\), zero otherwise. For the input
test use the same construction without conjugation, obtaining
\(V_1(b)f'_b\). The cell measures contribute \(m_1m_2 w_aw_b\) to the
bilinear form. The test normalizations reduce this to \(\sqrt{m_1m_2} w_aw_b\).

\subsection{Linearization on a pair of cells}

Taylor expansion gives
\begin{equation}\label{eq:taylor}
 \frac{\Psi(a+ru,b+rv)}{h}
 =\frac{\Psi(a,b)}{h}
   +\frac{c_0}{r}\big(\phi_a(b)u+\phi_b(a)v\big)
   +R_{ab}(u,v),\qquad c_0=\frac{2r^2}{h}.
\end{equation}
In particular \(2\le c_0<8\). On a fixed box containing the
rescaled cells the remainder and its first derivatives are
\(O(r^2/h)\), and derivatives of order \(j\ge2\) are \(O_j(r^j/h)\).
These bounds are uniform by the fixed separation of the patches.

Multiply \(b_0(a+ru,b+rv)e^{\ii R_{ab}(u,v)}\) by a smooth cutoff
equal to one on that box and supported inside a larger square of
side \(L\). Periodize on the larger square and write its Fourier
series as
\[
 \sum_{j,k\in\mathbb Z} c_{jk}(a,b)
                  e^{2\pi\ii ju/L} e^{2\pi\ii kv/L},\qquad
 \sup_{a,b}\abs{c_{jk}(a,b)}\lesssim_N(1+\abs j+\abs k)^{-N}
\]
for every \(N\), by integration by parts. For fixed \(j,k\) multiply
\(f_a\) by the first mode and \(f'_b\) by the second. Each modified
function still depends on its own center alone. The integrals of
the two linear phases in \eqref{eq:taylor} now have absolute values
\(P^{(j)}_{ab}\) and \((P')^{(k)}_{ba}\) of the form
\eqref{eq:transforms}.

Only after these integrations do we take absolute values in the sum
over center pairs. Apart from \((2\pi h)^{-1/2}\sqrt{m_1m_2}\), the contribution
for \(j,k\) is bounded by
\[
 \sup_{a,b}\abs{c_{jk}(a,b)}
 \sum_{a,b} w_a w_b\,U(a)V_1(b)P^{(j)}_{ab}(P')^{(k)}_{ba}.
\]
Equations \eqref{eq:density} and \eqref{eq:norm} allow us to apply
Corollary~\ref{cor:bilinear} uniformly in \(j,k\). Summing the
coefficients with \(N>2\) and then the finitely many patches yields
\begin{align}
 \big\|\ind_{E(w_1)}\Bop(h)\ind_{F(w_2)}\big\|_{2\to2}
 &\lesssim_\eta h^{-1/2} \sqrt{m_1m_2}
          (L_1L_2)^{1/6} r^{\kappa/3-\eta} \notag\\
 &\lesssim_\eta h^{1/2-d+\kappa/6-\eta/2}
                \left(\frac{w_1w_2}{h^2}\right)^{(1-d)/3}.
 \label{eq:finalnorm}
\end{align}
Since \(1/2-d+\kappa/6=(4-7d)/12\), taking \(\eta=2\eps\)
proves Theorem~\ref{thm:fup}.

\section{Limits of the estimate}\label{sec:limits}

At half dimension the energy exponent is \(3/4\), the density
costs \(1/2\), and the graph estimate gains \(1/12\) in \(r\).
Since \(r\asymp\sqrt h\), this is the gain \(1/24\) in \(h\).
The distance of the resulting upper bound from the conjectured
abscissa is
\[
       \frac{7\delta+2}{12}-\frac{\delta}{2}
          =\frac{\delta+2}{12}.
\]

\paragraph{Loss of cancellation.}
For probability weights and the full graph, the reciprocal pair distribution at each pin
is a probability in a bounded interval. Partitioning into \(O(1/r)\)
bins of width at most \(C_0r\) and applying Cauchy--Schwarz shows
that its energy is at least \(c r\). Even if one could replace
\(3d/2\) in \eqref{eq:energy} by \(1\) at \(d=1/2\), keeping all
other steps unchanged would give an exponent of only
\((1-1/2)/6=1/12\) in \(h\). In particular the reduction to absolute
values discards the phases \(e^{\ii\Psi(a,b)/h}\) between distinct
center pairs.

\subsection{A logarithmic obstruction at the conjectural exponent}

For \(0<d<1\) the exponent corresponding to \(a_X=d/2\) is
\((1-d)/2\). Testing on an interval of length \(ch\) shows it
cannot be exceeded~\cite[(5.5)]{DZ}. Indeed, take \(\chi=1\) on
a product of separated small arcs meeting the limit set.
For small fixed \(c\) the phase on such an input interval centered
on the set varies by less than \(\pi/3\) after division by \(h\).
Its normalized indicator gives output of modulus \(\gtrsim1\)
on the other arc, where the neighborhood has length \(\gtrsim h^{1-d}\).
Write \(B_t=\ind_{\Lambda(1/t)}\Bop(1/t)\ind_{\Lambda(1/t)}\).
The fourth Schatten moment
\(\|B_t\|_{\mathcal S_4}^4=\|B_t^*B_t\|_{\mathrm{HS}}^2\)
is the sum of the fourth powers of the singular values.
For a related use of fourth powers in resonance counting see
Cunningham~\cite[Propositions~3.1--3.2]{Cu}.

\begin{proposition}\label{prop:log}
Let \(\Lambda\subset\T\) be \(d\)-regular, \(0<d<1\).
If the cutoff in \eqref{eq:operator} is nonzero at a point of
\(\Lambda\times\Lambda\), then for all sufficiently large \(T\),
\begin{align}
 \frac1T\int_T^{2T}\|B_t\|_{\mathcal S_4}^4\dd t
      &\asymp T^{3d-2}\log T,\label{eq:schatten}\\
 \frac1T\int_T^{2T}\|B_t\|_{2\to2}^2\dd t
      &\gtrsim T^{d-1}\log T .\label{eq:log}
\end{align}
\end{proposition}

Each geometric range of separations between input points will
contribute the same order of magnitude. We first rule out concentration of the
relevant Fourier energy at frequencies below the integration band.

\begin{lemma}\label{lem:band}
Suppose \(\sigma\) is a probability on a bounded real interval and
\(\sigma(B(x,s))\asymp s^d\) for \(x\in\operatorname{supp}\sigma\),
\(A/R\le s\le1\), where \(A\ge1\) is fixed and \(0<d<1\).
Uniformly for large \(R\), with
\(\widehat\sigma(\xi)=\int e^{-\ii\xi x}\dd\sigma(x)\),
\[
          \int_R^{2R}|\widehat\sigma(\xi)|^2\dd\xi\asymp R^{1-d}.
\]
\end{lemma}

\begin{proof}
A Gaussian majorant on the frequency interval bounds the integral by
\[
 C R\iint e^{-cR^2(x-y)^2}\dd\sigma(x)\dd\sigma(y)\lesssim R^{1-d}
\]
by Fourier inversion and summation over dyadic annuli outside
\(|x-y|\le A/R\). For the lower bound, suppose the integral is \(o(R^{1-d})\) along a sequence \(R\to\infty\),
allowing \(\sigma\) to vary. Dilate by \(x\mapsto Rx\) and multiply
the resulting measure by \(R^d\), obtaining \(\lambda_R\).
Every interval of radius \(s>0\) has mass \(O((1+s)^d)\), by moving
its center to the support and using the total mass \(R^d\) at large
scales. Take a nonzero Schwartz function \(K\) with smooth Fourier
transform supported in \((1,2)\). Plancherel gives
\[
 \|K*\lambda_R\|_2^2\lesssim R^{2d-1}
          \int_R^{2R}|\widehat\sigma(\xi)|^2\dd\xi=o(R^d).
\]

Fix \(M\ge2A\). For each support point \(x\) there is a gap of
length \(2M\) in \([x-HM,x]\) for a sufficiently large fixed \(H\)
and \(R\gg HM\). Otherwise we can find \(\gtrsim H\) support points
there with disjoint radius \(M\) balls. Their mass
\(\gtrsim HM^d\) exceeds the upper bound \(O((HM)^d)\).
Choose \(x\)'s in a maximal \(8HM\)-separated family. There are
\(\gtrsim(R/(HM))^d\) of them by covering. For each take the
first support point \(p\) to the right of its gap, so
\((p-M,p)\) is empty and the intervals \([p-M,p+M]\) are disjoint.
The least integral of \(|K*\lambda_R|^2\) over these intervals
tends to zero for fixed \(M\).

Now let \(M\to\infty\) along a diagonal subsequence for which this
integral tends to zero and translate the corresponding \(p\)'s
to zero. The uniform local bounds give a vaguely convergent
subsequence. Its limit \(\lambda\) is supported on \([0,\infty)\)
and is nonzero by the lower mass bound on \([-2A,2A]\).
The convolutions converge locally uniformly by Schwartz decay and
the uniform growth bound. Hence \(K*\lambda=0\), and
\(\widehat\lambda\) vanishes as a distribution on an open interval
where \(\widehat K\ne0\).

For completeness, \(d<1\) makes \((1+x)^{-1}\dd\lambda(x)\)
finite by dyadic summation. Its transform
\[
       F(z)=\int_0^\infty e^{-\ii zx}(1+x)^{-1}\dd\lambda(x)
\]
is bounded and holomorphic in the lower half-plane and continuous
up to the boundary. On the interval just found, \(F+\ii F'=0\)
in boundary distributions. Thus \(F(\xi)=c e^{\ii\xi}\) there.
Reflection of \(F(z)-c e^{\ii z}\) across the interval gives the
same identity throughout the lower half-plane. Boundedness on the
negative imaginary axis forces \(c=0\), contradicting \(F(-\ii)>0\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:log}]
We first compute on a rectangle in angular coordinates. Take two
separated small arcs meeting \(\Lambda\), with endpoints outside
\(\Lambda\). Such arcs exist since \(0<d<1\).
Thicken the two pieces of \(\Lambda\) by angular distance \(c/T\)
for fixed \(c>0\) and let \(\mu,\nu\) be normalized arclength on these
thickenings. Each piece is regular, since it is separated from the
rest of the set. For \(C/T\le s\le1\) a ball of radius \(s\) about
a point of a thickening contains length \(\asymp s^d T^{d-1}\)
of that thickening. Indeed, packing at scale \(1/T\) inside the
concentric ball of radius \(2s\) gives the upper bound. Covering
the original piece in a ball of radius \(s/2\) about a nearest point
requires \(\gtrsim_c(sT)^d\) centers in a maximal \(3c/T\)-separated
net, giving the lower bound for large fixed \(C\).
Thus the lengths are \(\asymp T^{d-1}\) and the probabilities are
regular down to \(C/T\).

Let \(A_t:L^2(\nu)\to L^2(\mu)\) have kernel \(e^{\ii t\Phi(x,y)}\),
where \(\Phi=2\log|e^{\ii x}-e^{\ii y}|\).
For \(s=|y-y'|>0\), the function
\(x\mapsto(\Phi(x,y)-\Phi(x,y'))/s\) is uniformly bi-Lipschitz,
as \(\partial_{xy}\Phi=\frac12\csc^2((x-y)/2)\).
Let \(L\) bound both Lipschitz constants. The pushforward of \(\mu\)
obeys Lemma~\ref{lem:band} at \(R=Ts\) with \(A\ge\max(1,LC\sup s)\),
since radii at least \(A/(Ts)\) pull back to radii at least \(C/T\)
in the lower bound. The Gram kernel thus
satisfies
\[
 \frac1T\int_T^{2T}|(A_t^*A_t)(y,y')|^2\dd t
       \asymp (Ts)^{-d}\qquad(Ts\ge R_0).
\]
For each \(y\), annuli \(b/J<|y-y'|\le b\) have \(\nu\)-mass
\(\asymp b^d\) for large fixed \(J\), by subtracting the two ball
bounds. Take \(b\) decreasing geometrically by \(J\) from a small
constant, keeping \(b\ge J\max(C,R_0)/T\).
There are \(\asymp\log T\) such annuli and each contributes
\(\asymp T^{-d}\). Larger separations contribute \(O(T^{-d})\)
by the same kernel estimate, smaller ones \(O(T^{-d})\) by the
mass bound and the trivial kernel bound. Hence
\[
  \frac1T\int_T^{2T}\|A_t\|_{\mathcal S_4}^4\dd t
               \asymp T^{-d}\log T .
\]
Returning to arclength and restoring the kernel normalization multiplies
the fourth moment by the square of the product of the two lengths
times \((t/(2\pi))^2\), a factor \(\asymp T^{4d-2}\).

Restrictions on either side can only decrease a Schatten norm.
Multiplication of the kernel by a fixed smooth amplitude on the
rectangle increases the norm by at most a constant factor. Indeed
a smooth extension has an absolutely summable Fourier series, and
each mode acts by unitary multiplication on both sides. For the upper
bound, cover the part of \(\Lambda\times\Lambda\) in the support
of \(\chi\) by finitely many such open rectangles and use a smooth
partition of unity. For large \(T\) their union covers all relevant
pairs by compactness. Since the endpoints lie off \(\Lambda\),
the fixed thickenings with \(c=2\) cover the moving neighborhoods
in each rectangle. The triangle inequality gives the upper bound
in \eqref{eq:schatten}. For the lower bound choose a rectangle
where \(\chi\) is bounded away from zero. Use \(c=1/4\) so the
fixed thickenings lie inside the moving neighborhoods, and multiply
by \(1/\chi\) on this smaller product to recover the kernel just
estimated. Finally
\[
 \|B_t\|_{\mathcal S_4}^4\le\|B_t\|_{2\to2}^2\|B_t\|_{\mathrm{HS}}^2
      \lesssim T^{2d-1}\|B_t\|_{2\to2}^2
\]
by the upper bound on neighborhood length. This gives \eqref{eq:log}.
\end{proof}

The logarithm comes from equality of the two dimensions. Indeed,
with \(d_1\)- and \(d_2\)-regular sets on the output and input sides,
respectively, \(0<d_1,d_2<1\), each annulus contributes
\(\asymp T^{-d_1}b^{d_2-d_1}\) before normalization. If \(d_1\ne d_2\)
the sum is comparable to \(T^{-\min(d_1,d_2)}\). The two omitted tails
are \(O(T^{-d_1})\) and \(O(T^{-d_2})\). With a cutoff nonzero at a
pair of points of the two sets, the mean in \eqref{eq:schatten} is
therefore comparable to \(T^{2(d_1+d_2)-2-\min(d_1,d_2)}\).

\paragraph{Exceptional frequencies.}
At half dimension, for integer \(T\) and any \(\eps>0\),
\[
  \sup_{n\le t\le n+1}\|B_t\|_{2\to2}\le T^{-1/8+\eps}
\]
for all but \(O_\eps(T^{1-4\eps}\log T)\) integers \(T\le n<2T\).
Indeed let \(\widetilde B_v\) use the fixed neighborhoods of chordal
width \(2/T\). The proof of the upper bound in \eqref{eq:schatten}
applies with these widths by taking \(c=4\). For \(t,v\) in the same
unit interval the factor \(e^{\ii(t-v)\Phi}\) has uniformly bounded
derivatives of every order on the support of \(\chi\). The Fourier
series argument and restriction therefore give
\(\|B_t\|_{2\to2}\lesssim\|\widetilde B_v\|_{\mathcal S_4}\).
Integrate the fourth power in \(v\) over each such interval and
sum to obtain the claim. The possible exceptions preclude a direct
application of the spectral transfer theorem at this exponent.

In the opposite direction, \eqref{eq:log} implies that the norm
is at least a constant times
\(h^{(1-d)/2}\sqrt{\log(1/h)}\) along a sequence \(h\to0\).
This is consistent with every positive exponent loss at the
conjectural gap. A norm lower bound does not give a sequence of
resonances. At \(\delta=1/2\), Jakobson and Naud
\cite[Theorem~1.2]{JN} give \(a_X\ge0\), while
Theorem~\ref{thm:edge} gives \(a_X\le11/24\).
Recurrence near the conjectured line \(\re s=1/4\) remains
unresolved by these estimates.

\appendix
\section{An alternative proof from the planar Furstenberg theorem}\label{sec:alternative}

We give a proof of Proposition~\ref{prop:incidence} that avoids a
two-ends theorem. We use \(0<d<1\) and
\(\tau=\min(d,1-d/2)\) as in Section~\ref{sec:lines}.
The normalized theorem below bounds the \emph{fraction} of the
directions in each interval. Our hypothesis controls only their
number. To recover the power \(M^{3/2}\) we find blocks of scales
on which the normalized estimate applies with different exponents.

\subsection{The normalized direction estimate}

We use the following convention along sequences of dyadic meshes \(u\to0\).
A positive factor \(u^{o(1)}\) has logarithm \(o(\log(1/u))\).
For instance, \(A\ge B u^{o(1)}\) means \(A\ge B u^\nu\) eventually
for each fixed \(\nu>0\). All such estimates for
families are uniform over their members.

Here is the form of Ren and Wang~\cite[Theorem~4.1]{RW} we use.
Let the nonempty family \(\mathcal P\) of mesh \(u\) squares in a
bounded box have fraction at most \(u^{-o(1)}\ell^{2\tau}\) in each ball
of radius \(u\le\ell\le1\). Give each square \(m\) incident dyadic
\(u\)-tubes, at most a fraction \(u^{-o(1)}\ell^s\) of them in each
slope interval of length \(\ell\), where \(0<s\le d\). Then the union
of the tube families has cardinality at least
\begin{equation}\label{eq:RW}
 m\,u^{-\min\{2\tau,(s+2\tau)/2,1\}+o(1)}
      =m\,u^{-\tau-s/2+o(1)} .
\end{equation}
Indeed \(s\le d\le 2\tau\) and \(\tau+d/2\le1\). For each fixed loss in their
conclusion, the allowed power losses in the two hypotheses dominate
the subpower factors for small \(u\). A tube here consists of the
lines whose parameters lie in one mesh square, viewed as a union in
the point plane. The slope condition implies the requisite condition
on parameter squares by projection. A fixed affine change of the
two coordinate scales and a translation put the box and slopes in
the ranges of that theorem. This costs bounded covering factors.
An actual incidence survives rounding the point and line to their
respective squares.

\begin{lemma}\label{lem:weighted}
For a sequence of weighted configurations suppose
\(\sum_{p\in B(p_0,\ell)}w_p\le K\ell^{2\tau}\) for
\(u\le\ell\le1\), with \(K>0\). At every positive-weight label choose a nonempty family of
lines through its point in distinct mesh \(u\) slope intervals.
Suppose the slope fractions obey the bound above for a fixed \(0<s\le d\). Then
\begin{equation}\label{eq:weighted}
  N_u(\mathcal U)\ge (W/K)\,u^{-\tau-3s/2+o(1)} .
\end{equation}
\end{lemma}

\begin{proof}
We may assume \(W>0\). Divide weights by \(K\) and a fixed constant
so that the ball bound has constant one and the new total mass, denoted
again by \(W\), is at most one. We first make the total mass comparable
to one without losing the ball bound by more than a logarithm.

Take \(\lceil1/W\rceil\) independent copies of the configuration,
each translated by a uniform vector in the unit square, with its lines
translated by the same vector. For a fixed dyadic square of side
\(\ell\), each copy contributes at most \(C\ell^{2\tau}\) and the
expected total is \(O(\ell^2)\). For independent \(0\le Z_j\le1\),
\[
 \Pr\left(\sum_j Z_j>L\right)
 \le \exp\left(-L+(\mathrm e-1)\sum_j\mathbb E Z_j\right),
\]
by \(e^t\le 1+(\mathrm e-1)t\) on \([0,1]\). Apply this with
contributions divided by \(C\ell^{2\tau}\). The sum of their means is
bounded. A union bound over \(O(u^{-2})\) dyadic squares at all
scales from \(u\) to one gives a realization with mass
\(O(\log(2/u)\ell^{2\tau})\) in each square.

Lemma~\ref{lem:round} with \(K\asymp\log(2/u)\) yields
\(\gtrsim u^{-2\tau}/\log(2/u)\) separated labels. Keeping one
per occupied square after the fixed coordinate change costs a bounded
factor. Their normalized counts therefore have the required
\(u^{-o(1)}\) loss. Retain the directions of each selected label,
merging boundedly many per slope interval if the grid changes.
The slope bound at \(\ell=u\) gives a minimum degree
\(m\ge u^{-s+o(1)}\). Trim to \(m\) evenly spaced ranks in increasing
slope order. Among \(D\ge m\) directions, a run of \(q\) consecutive
ranks retains at most \(mq/D+2\) of them. Since
\(2/m\le u^{-o(1)}\ell^s\), the slope bound persists.

A translation by \((a,b)\) acts on parameters by
\((\theta,e)\mapsto(\theta,e+b-a\theta)\). Its Lipschitz constant is
bounded uniformly, so all copies together use at most
\(O(W^{-1}N_u(\mathcal U))\) cells of parameters. Comparing with
\eqref{eq:RW} and restoring the weight scale proves the lemma.
\end{proof}

\subsection{A common profile for the direction trees}\label{sec:trees}

Suppose that \eqref{eq:incidence} fails with a fixed power loss along
a sequence \(r=2^{-n}\to0\). It suffices to consider such sequences,
since the conditions give bounded \(W,M\) for \(r\) bounded below.
We may assume \(W>0\). At each point retain a unit dyadic slope
interval containing the largest number of chosen intervals. There
are boundedly many possible roots, so we retain \(\gtrsim M\) leaves
at each point. The depth \(j\) nodes are the occupied intervals of
length \(2^{-j}\) inside that root. Unless otherwise stated, a depth
\(tn\) is rounded down.

We will pass to subfamilies of flags several times. The following
pruning rule makes the weight losses explicit. Given a selection of
fraction \(f>0\) of the total flag weight, work from the leaves to the
roots. At a node with \(m_0\) original leaves discard all remaining
leaves there if their number is less than
\[
                 \frac{f}{2(n+1)}\,m_0 .
\]
At each depth the cost is at most \(f/(2(n+1))\) times the original
total flag weight, by summing \(w_p m_0\) over nodes. At least half
the selected weight survives. Every node that still has leaves at the
end retains the stated fraction of its original count, since a later
deletion at an ancestor would remove that entire node.

\begin{lemma}\label{lem:profile}
After retaining at least \(r^{o(1)}W\) point mass and passing to a
subsequence, there is a nondecreasing \(1\)-Lipschitz function
\(H:[0,1]\to\R\) with \(H(0)=0\) such that
\begin{align}
 M&=r^{-H(1)+o(1)},\qquad H(1)-H(a)\le d(1-a), \label{eq:suffix}\\
 \#\{\text{descendants at depth }bn\}
   &=r^{-[H(b)-H(a)]+o(1)}\quad(0\le a\le b\le1) . \label{eq:tree}
\end{align}
The count in \eqref{eq:tree} holds uniformly for every surviving node
at depth \(an\). For trees stopped at any depth \(bn\), selection of
a fraction \(r^{o(1)}\) of the terminal flag weight followed by the
pruning rule preserves \eqref{eq:tree} through that depth and costs
at most a subpower factor of point mass.
\end{lemma}

\begin{proof}
For each flag record the integer parts of the base-two logarithms of
the leaf counts of its ancestors at depths spaced by
\(\lceil\sqrt n\rceil\), including \(0,n\). There are at most
\((n+1)^{O(\sqrt n)}=2^{o(n)}\) records. Choose one carrying a fraction
\(f=2^{-o(n)}\) of the flag weight and prune. The total surviving
point mass is at least \(r^{o(1)}W\), since no point has more than
\(M\) leaves.

At each recorded depth the remaining leaf counts differ by at most
a factor \(2^{o(n)}\). Between two consecutive recorded depths, each
surviving parent has at most \(2^{\lceil\sqrt n\rceil}\) surviving
children at the next recorded depth. Their leaf counts are comparable
up to \(2^{o(n)}\), so along any surviving path the two recorded counts
also differ by at most \(2^{o(n)}\). Interpolation by monotonicity
gives uniform comparability at every depth.

Along one surviving path write \(m_j\) for its leaf count at depth
\(j\), and set \(H_n(j/n)=n^{-1}\log_2(m_0/m_j)\). The number of
descendants at a later depth is the ratio of the corresponding leaf
counts up to \(2^{o(n)}\), by partitioning the leaves there. This
ratio is at most \(2^{(b-a)n+o(n)}\). The linearly interpolated
\(H_n\) are nondecreasing with increments at most \(b-a+o(1)\).
A diagonal subsequence on rational depths thus converges uniformly
to a function \(H\) as claimed. The root counts are \(M2^{o(n)}\).
The angular hypothesis at depth \(an\) bounds the leaf count by
\(O(2^{dn(1-a)})\), giving \eqref{eq:suffix}.

For a stopped tree use its depth \(bn\) nodes as leaves. Pruning a
subpower fraction changes each surviving ancestor's leaf count by
at most a subpower factor. Taking ratios proves the last assertion,
including the mass bound by comparability of the root counts.
\end{proof}

We only know the upper bound in \eqref{eq:suffix} for increments
ending at \(1\). To obtain useful intermediate blocks, fix \(J\ge1\)
and \(\gamma=d/J\). For \(j=0,\ldots,J\) minimize \(H(t)-j\gamma t\)
on \([0,1]\), choosing \(0\) and \(1\) at the two ends. These choices
are valid by monotonicity and \eqref{eq:suffix}. Adding the minimizing
inequalities for two different slopes shows that the minimizers are
nondecreasing. Skip repeated endpoints. For a nonempty interval
\([a,b]\) between successive distinct values, let \(s=j\gamma\)
where \(j\) is the last index at \(a\). Minimality at \(a\) for \(s\)
and at \(b\) for \(s+\gamma\) gives
\begin{equation}\label{eq:block}
 \begin{aligned}
 H(t)-H(a)&\ge s(t-a) &&(a\le t\le b),\\
 H(b)-H(a)&\le (s+\gamma)(b-a).
 \end{aligned}
\end{equation}
Only the initial block can have \(s=0\).

\subsection{Induction over the blocks}\label{sec:induction}

For a block endpoint \(b\) let \(L(b)=3\gamma b/2\). We claim that
at resolution \(r^b\) the line count satisfies
\begin{equation}\label{eq:induction}
 N_{r^b}(\mathcal U)\ge
 W r^{-b\tau-3H(b)/2+L(b)+o(1)}.
\end{equation}
We use \(r^t\) for \(2^{-\lfloor tn\rfloor}\) when specifying a mesh.
The claim is for \emph{any} sequence of bounded weighted configurations
with \eqref{eq:band} down to \(r^b\) and direction trees satisfying
\eqref{eq:tree} through \(b\), with one representative slope per
terminal interval. Here \(W\) refers to the current configuration.
In particular the original angular counting hypothesis need not
hold for these shorter trees. This formulation permits localization
and the last assertion of Lemma~\ref{lem:profile}.
For subsequent pruning on any such trees the same ratio proof applies. Estimates are uniform
in the following sense. A failure by a fixed power for a sequence of
individual configurations, even if chosen from larger families, would
contradict the claim for that sequence.

For a block \([a,b]\), each occupied interval at \(an\) carries
\(r^{-[H(b)-H(a)]+o(1)}\) terminal directions. After rescaling it to
unit size, any interval of relative length \(r^{t-a}\), \(a\le t\le b\),
meets boundedly many nodes at \(tn\). By \eqref{eq:tree} its fraction
of the terminal directions is at most
\begin{equation}\label{eq:relative}
 r^{H(t)-H(a)+o(1)}\le r^{s(t-a)+o(1)} .
\end{equation}
This gives the normalized slope condition at every relative scale.
The endpoints are fixed, so a subpower factor in \(r\) is also one
in \(r^{b-a}\).

For the first block, \(a=0\). If \(s>0\), setting \(k=\ell\)
in~\eqref{eq:band} gives the ball hypothesis of
Lemma~\ref{lem:weighted}, by covering the bounded range of
\(v-\theta z\) on the ball by a bounded number of intervals of length
\(\ell\). We obtain at least \(W r^{-b\tau-3sb/2+o(1)}\) cells.
If \(s=0\), keep just one flag per point. In any output cell the
corresponding points lie in a band of width \(O(r^b)\) about a line
with a single representative slope, since \(z\) is bounded.
Equation~\eqref{eq:band} at \(\ell=1\), with a bounded cover of
the point box, gives at most \(O(r^{b\tau})\) weight there. Either bound
implies \eqref{eq:induction} since \(H(b)\le(s+\gamma)b\).

Now suppose \(a>0\) and the claim holds at \(a\). Set
\[
 R=r^a,\qquad S=r^b/R,\qquad M_0=r^{-H(a)},\qquad
 K=R^\tau M_0^{-1/2}r^{-L(a)-\xi}
\]
with \(\xi>0\) fixed for now. At depth \(an\) choose a \emph{single}
slope \(\theta_I\) in each occupied interval \(I\), common to all
points using \(I\) and in the allowed range. Call \((p,I)\) a prefix
flag. Group the prefix flags into cells \(D=(I,J')\), where \(J'\)
is the mesh \(R\) interval containing \(v-\theta_I z\).
Writing \(b_D\) for its left endpoint, use the coordinates
\begin{equation}\label{eq:strip}
  p_D=\big(z,(v-\theta_I z-b_D)/R\big).
\end{equation}
Each prefix flag contributes \(w_p\) once to its cell. Denote this
measure in the new coordinates by \(\mu_D\).
Call a prefix flag bad if for some dyadic \(S\le\ell\le1\),
\begin{equation}\label{eq:bad}
     \mu_D(B(p_D,\ell))>K\ell^{2\tau}.
\end{equation}

\begin{lemma}\label{lem:crowding}
The bad flags carry a fraction \(o(1)\) of the prefix flag weight.
\end{lemma}

\begin{proof}
Otherwise, pass to a subsequence with a fixed positive bad fraction.
One radius \(\ell\) witnesses \eqref{eq:bad} for a fraction
\(r^{o(1)}\) of all prefix weight since there are \(O(n)\) choices.
Partition the original point plane into squares of side \(\ell\).
If \(q_D\in B(p_D,\ell)\) in the same cell, then
\[
  \abs{z_q-z_p}\le\ell,\qquad
  \abs{(v_q-\theta_I z_q)-(v_p-\theta_I z_p)}\le R\ell.
\]
Thus \(\abs{v_q-v_p}\lesssim\ell\). Enlarge each square by a fixed
factor so that all neighbors of every witness in it lie in the
enlargement. By bounded overlap, some square of positive witness weight contains
witness weight
at least \(r^{o(1)}\) times the full prefix weight in its enlargement.
Let \(W_*\) be the point mass of that enlargement, whose prefix weight
is \(W_* M_0 r^{o(1)}\).

In the enlargement use the isotropic change
\begin{equation}\label{eq:isotropic}
  (z,v)\longmapsto ((z-z_*)/\ell,(v-v_*)/\ell),
  \qquad w_p\longmapsto w_p/\ell^{2\tau},
\end{equation}
where \((z_*,v_*)\) is the center. The band bound holds down to mesh
\(R\) in this box. Indeed a ball and band of sizes \(t,k\) there
pull back to sizes \(\ell t,\ell k\), and
\(\ell k\ge\ell R\ge SR\). Select the witnessed prefix flags in the
inner square and prune as in Lemma~\ref{lem:profile}. Apply the claim
at \(a\) to these localized flags. The number of occupied parameter
cells of side \(R\) in the new coordinates is at least
\begin{equation}\label{eq:lower-crowd}
  \frac{W_*}{\ell^{2\tau}}\,R^{-\tau}M_0^{3/2}r^{L(a)+o(1)} .
\end{equation}

Choose one surviving witness per such output cell. All its neighbors
in \eqref{eq:bad} have exactly the same slope \(\theta_I\). Under
\eqref{eq:isotropic} the intercept becomes
\((v-\theta_I z-v_*+\theta_I z_*)/\ell\), so neighboring intercepts
differ from the witness by at most \(R\). Consequently a bounded
neighborhood of each output cell contains more than \(K\ell^{2\tau}\)
in \emph{original} flag weight. Count all the neighbors in the
enlargement, including those removed by pruning. Each flag can be
charged to only boundedly many of the chosen cells, giving the upper
bound
\[
                  \frac{W_* M_0}{K\ell^{2\tau}}\,r^{o(1)} .
\]
Dividing by \eqref{eq:lower-crowd} gives \(r^{\xi+o(1)}\), a
contradiction.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:incidence}]
Discard the bad prefix flags, retaining \emph{all} terminal directions
of every remaining one. In each cell \(D\) the remaining measure in
\eqref{eq:strip} has mass \(O(Kt^{2\tau})\) in every ball of radius
\(S\le t\le1\). Center a doubled ball at a remaining point and
round up to a dyadic radius. Near radius one first cover by a bounded
number of smaller balls. The line parameters in these coordinates are
\[
       \left(\frac{\theta-\theta_I}{R},
             \frac{v-\theta z-b_D}{R}\right).
\]
They lie in a bounded box. Translation of the rescaled mesh
can put two original slope intervals in one new interval. Keeping
one representative in each occupied interval costs at most a factor
of two and preserves the normalized bound. By \eqref{eq:relative}, with \(s>0\),
Lemma~\ref{lem:weighted} at mesh \(S\) gives at least
\((W_D/K) S^{-\tau-3s/2+o(1)}\) cells, where \(W_D\) is the retained
mass in \(D\). The error is uniform since a violating sequence of
cells would violate the lemma.

A mesh \(RS\) output cell meets only boundedly many parent cells.
Indeed, its slope determines \(I\) up to bounded ambiguity, and
\(\abs{(v-\theta_I z)-(v-\theta z)}\lesssim R\). Since
\(\sum_D W_D=W M_0 r^{o(1)}\), summation gives
\begin{align*}
 N_{RS}(\mathcal U)
 &\ge \frac{W M_0}{K}\,S^{-\tau-3s/2}r^{o(1)}\\
 &= W R^{-\tau}M_0^{3/2}S^{-\tau-3s/2} r^{L(a)+\xi+o(1)}\\
 &\ge W r^{-b\tau-3H(b)/2+L(b)+\xi+o(1)}
\end{align*}
by \eqref{eq:block}. As \(\xi>0\) is arbitrary, this proves
\eqref{eq:induction} at \(b\) in logarithmic exponents. The number
of blocks is fixed. At \(b=1\), Lemma~\ref{lem:profile} recovers
\(M\) and the original mass up to subpower factors. Choosing \(J\)
so that \(3\gamma/2<\eta\) contradicts the assumed failure of
\eqref{eq:incidence}.
\end{proof}

The two changes of scale have different purposes. The strip map
\eqref{eq:strip} keeps \(z\) unchanged so that a variation \(R\) in
slope remains visible after the transverse dilation. The isotropic
map \eqref{eq:isotropic} keeps slopes unchanged and tests only the
coarser line count inside the original point box.

\section{An extension to nonlinear phases}\label{sec:nonlinear}

The gain from using the same graph twice does not require exact
straight lines. We give the extension using the incidence theorem
for transversal families of O'Regan, Wu and Yi~\cite[Theorem~4.6]{OWY}.
Only this appendix uses that theorem. The two differential conditions
below are those of Cohen and Dyatlov~\cite[(1.7) and (1.9)]{CD}.
For an uncertainty principle under weak branching assumptions see
also their Theorem~1.1 in~\cite{NUP}.

\begin{theorem}\label{thm:phase}
Let \(\Theta\) be smooth and real on an open subset of \(\R^2\),
and let \(b_0\) be smooth and compactly supported there. Assume
on the support that
\[
  \Theta_{xy}\ne0,\qquad \partial_x\partial_y\log|\Theta_{xy}|\ne0 .
\]
Then \eqref{eq:fup} holds on the real line for the operator with
kernel \((2\pi h)^{-1/2}e^{\ii\Theta(x,y)/h}b_0(x,y)\), with
the same dimensions, widths and covering hypotheses as in
Theorem~\ref{thm:fup}. The constant may also depend on \(\Theta,b_0\).
\end{theorem}

For example, suppose the sets satisfy \eqref{eq:upper} only down to
\(h^\rho\), with \(1/2\le\rho\le1\). Taking \(w_1=w_2=h^\rho\) and
then restricting back to the sets gives the exponent
\[
 \frac{4-7d}{12}-\frac{2(1-d)}3(1-\rho)-\eps .
\]
This applies in particular to the regular sets of
\cite[Theorem~1.4]{CD} in the common dimension range.

\begin{proof}
By a finite partition work in a small rectangle. Fix a larger one
on which both conditions hold before shrinking the inner one.
Write \(\phi_a(b)=\Theta_x(a,b)\), and \(\widetilde\phi_b(a)=\Theta_y(a,b)\)
for the transposed phase. We prove \eqref{eq:energy} for the new \(\phi\)
with the equal point weights \(c_Br^d\) on \(B\) used in
Section~\ref{sec:operator}. No separation between the two coordinate
intervals is needed. The issue is that for \(b,c\) close, the
functions \(a\mapsto\phi_a(b)+\phi_a(c)\) can be much closer than
their parameters. We choose both an output coordinate and a pin
coordinate to remove this degeneracy.

\paragraph{A coordinate for the pin.}
By monotonicity define \(m\) by
\[
  \phi_a(m)=\tfrac12\big(\phi_a(b)+\phi_a(c)\big).
\]
This is a uniformly bi-Lipschitz change of the output at fixed \(a\).
Put \(v_0=(b+c)/2\), \(q=(b-c)/2\). Evenness in \(q\) and Taylor
expansion give
\begin{equation}\label{eq:mean}
 m=v_0+q^2 H(a,v_0,q^2),\qquad
 H(a,v_0,0)=\frac{\Theta_{xyy}(a,v_0)}{2\Theta_{xy}(a,v_0)} .
\end{equation}
Here \(H\) is smooth up to \(q^2=0\). Indeed an even smooth
function of \(q\) is smooth in \(q^2\) on the closed half-line,
as follows by Taylor expansion with differentiated remainders
to arbitrary order. The second phase condition says exactly that
\(\partial_a H(a,v_0,0)\ne0\).

Use the same separation \(D\), patch center \(o\) and pin groups
of length \(r/D\) as in Section~\ref{sec:reciprocal}. The diagonal
piece and bounded patch overlap follow as before since \(m-v_0=O(D^2)\).
Within one patch put \(v=v_0-o\), \(z=q^2/D\) and set
\[
 V=v/D,\quad Z=z/D,\quad s=H(a,o,0),\quad x=Ds/\lambda_0,\quad \lambda_0=1/16 .
\]
We have \(|V|\le1/2\), \(1/4\le Z\le1\). On a slightly larger
pin interval the inverse \(a=a_o(s)\) has uniformly bounded
derivatives. On the range of the original pins define
\[
 E_D(s,V,Z)=Z\,\frac{H(a_o(s),o+DV,D^2Z)-H(a_o(s),o,0)}{D}.
\]
Use a smooth cutoff in \(s\) equal to one on this range and supported
inside the extended range, and extend by zero. All fixed-order
derivatives in \(s,V,Z\) are uniformly bounded, by the integral
mean value formula and the fixed margin in the pin interval.
Thus \(m-o=g_{v,z}(x)\) at the pins, where on \([-2,2]\)
\begin{equation}\label{eq:curve}
  g_{v,z}(x)=v+\lambda_0 xz+D^3 E_D(\lambda_0 x/D,v/D,z/D).
\end{equation}
All the pin coordinates are in \([-1,1]\) by taking the original
rectangle small. The cubic remainder is important here. Two
\(x\)-derivatives and one parameter derivative still leave a
uniform bound.

\paragraph{Checking the incidence hypotheses.}
For \(j=0,1,2\) the last term of \eqref{eq:curve} has
\(j\)-th \(x\)-derivative \(O(D^{3-j})\), with parameter gradient
\(O(D^{2-j})\). Hence \(\|g_{v,z}\|_{C^2}\lesssim D\), which we
take less than one. For every \(x\) the map
\((v,z)\mapsto(g_{v,z}(x),g'_{v,z}(x))\) is uniformly bi-Lipschitz.
Indeed it differs from the invertible shear and scaling
\((v+\lambda_0 xz,\lambda_0 z)\) by a map of Lipschitz constant
\(O(D)\) on the parameter box. The \(C^2\) distance of two functions
is at most a constant times their parameter distance. Thus the
family is transversal in the sense of \cite[Definition~2.7]{OWY}.

Fix one ordering of \(b,c\). Their map to \((v,z)\) is uniformly
bi-Lipschitz since \(|q|=\sqrt{Dz}\asymp D\). At fixed \(c\),
\[
 \partial_b g_{v,z}(x)=\tfrac12+\lambda_0 x q/D+O(D^2),\qquad
 \partial_b g'_{v,z}(x)=\lambda_0 q/D+O(D).
\]
Both absolute values are bounded below, with fixed signs on the
allowed interval. For a rectangle with sides \(r\le k\le\ell\le1\)
in either order in the value and derivative plane, the inverse
Lipschitz bound confines \(c\) to length \(O(\ell)\). With \(c\)
fixed the shorter side confines \(b\) to length \(O(k)\). By
\eqref{eq:cover} the number of pairs is \(O((k\ell/r^2)^d)\).
This verifies the rectangular Katz--Tao hypothesis at every \(x\).

The functions are separated by a constant times \(r\) in \(C^2\).
Split them into boundedly many \(r\)-separated classes by coloring
the proximity graph, which has bounded degree by the inverse
Lipschitz bound. We have \(|\mathrm dx/\mathrm da|\asymp D\) and
\(|\partial_a m|\lesssim D^2\). Thus the representatives \(a_i\)
again move \(m\) by \(O(rD)\), and their \(x\)-coordinates satisfy
the same counting bound as the slopes in Section~\ref{sec:reciprocal}.
For every occurrence in an enlarged bin, select the mesh square
containing \((x,g_{v,z}(x))\) at the corresponding representative. Their counts on a single graph in any square of side \(\ell\)
are \(O((\ell/r)^d)\) by projection. Each horizontal cell meets only boundedly many
representatives, since its preimage has length \(O(r/D)\). This suffices since \(d\le\min(2d,2-2d)\).

\paragraph{The count.}
On a patch and in one class let \(N\) be the number of retained
functions, each with \(M\) selected squares after the common degree selection of Lemma~\ref{lem:heavy}.
For their union \(\mathcal P\), \cite[Theorem~4.6]{OWY} gives
\[
 NM\lesssim_\epsilon r^{-2d/3-\epsilon}
      |\mathcal P|^{2/3}N^{1/3},
 \qquad
 |\mathcal P|\gtrsim_\epsilon r^{d+3\epsilon/2}NM^{3/2}.
\]
Thus this class contributes at least a constant times
\(r^{-d+3\epsilon/2}M^{3/2}\) times its retained mass \(N c_B^2 r^{2d}\).
For fixed \(i,j\) and patch the horizontal coordinate is fixed and
the vertical coordinate lies in an interval of length \(O(r)\).
There are boundedly many patches per bin. Hence the sum of the
counts \(|\mathcal P|\) over classes, orderings and patches is
\(O(|U|)\), with \(U\) as in \eqref{eq:Z}.

To see the cancellation explicitly, denote the mass in
\eqref{eq:Z} by \(Z_U\) and the total retained mass by \(W'\).
The same degree selection gives
\[
 W'M\gtrsim (D/r)^d Z_U/\log(2/r),\qquad W'\lesssim yD^d .
\]
Combining with the sum of the incidence bounds gives
\[
 |U|\gtrsim_\epsilon
 r^{-3d/2+3\epsilon/2}(D/r)^d
 \frac{Z_U^{3/2}}{\sqrt y\,\log(2/r)^{3/2}} .
\]
Taking \(\epsilon\) small relative to \(\eta\) gives \eqref{eq:heavy}.
The mass argument following that lemma proves \eqref{eq:energy}
with \(\alpha=3d/2\).

Both phase assumptions are invariant under transposition. Apply
the same argument in the other order. In \eqref{eq:taylor} the
linear frequencies are now the two first derivatives of \(\Theta\),
with \(c_0=r^2/h\). The bounds for the remainder use only smoothness.
The proofs of Lemma~\ref{lem:graph}, Corollary~\ref{cor:bilinear}
and \eqref{eq:finalnorm} therefore give the claim.
\end{proof}

\clearpage
\section{Phases with zeros of finite order}\label{sec:finite}

For phases of the form
\[
              \Theta(x,y)=xy+f(x)g(y)
\]
we can allow the nonlinear phase condition to fail. Indeed,
\[
 \partial_x\partial_y\log|\Theta_{xy}|
       =\frac{f''(x)g''(y)}{(1+f'(x)g'(y))^2}.
\]
The loss near a zero can be computed using lines alone. We use
Proposition~\ref{prop:incidence}, independently of the transversal
family theorem. On a piece where the second derivatives are small,
the slopes associated to the pins move slowly. Grouping more pins
together quantifies the loss. Near a zero the size of the piece
gives a compensating bound on the volume.

\begin{theorem}\label{thm:finite}
Let \(f,g\) be smooth and real on neighborhoods of compact intervals
\(I,J\), respectively, with \(1+f'(x)g'(y)\ne0\) on \(I\times J\).
Assume that \(f''\) on \(I\) and \(g''\) on \(J\) have finitely many zeros,
all of order at most \(m\), where \(m\ge1\) is an integer. Let
\(T_h\) have kernel \((2\pi h)^{-1/2}e^{\ii\Theta(x,y)/h}b_0(x,y)\)
with a smooth amplitude compactly supported in the interior of the
rectangle. Under the covering hypotheses of Theorem~\ref{thm:fup}
on \(E\subset I,F\subset J\), for \(2/5<d<4/7\) and
\(h\le w_1,w_2\le h^{3/4}\) one has for each \(\eps>0\)
\begin{equation}\label{eq:finite}
 \|\ind_{E(w_1)}T_h\ind_{F(w_2)}\|_{2\to2}
 \lesssim_\eps h^{\beta_m-\eps}
       \left(\frac{w_1w_2}{h^2}\right)^{\gamma_m},
 \quad
 \begin{aligned}
 \beta_m&=\frac12-d+\frac{5d-2}{2(2m+5)},\\
 \gamma_m&=(1-d)\left(\frac12-\frac1{2m+5}\right).
 \end{aligned}
\end{equation}
The constant may depend on the fixed functions, intervals and covering data.
For \(d\ge1/2\) the estimate holds up to \(w_i\le\sqrt h\).
\end{theorem}

For example, \(xy+x^2y^3\) on a small square about the origin
has \(m=1\). At \(d=1/2\) this gives the exponent \(1/28\)
up to arbitrary positive loss at width \(h\).

\begin{proof}
We first track the cost of small second derivatives on a fixed
bounded rectangle with no zeros. Write the phase as
\(ab+F_0(a)G_0(b)\) up to terms in one variable. Assume uniform
smooth bounds, a uniform lower bound on the absolute mixed derivative
and
\[
 |F_0''|\asymp A_0,\qquad |G_0''|\asymp B_0,\qquad
 0<A_0,B_0\le1,\qquad \omega=A_0 B_0 .
\]
Use \(H\) for the semiclassical parameter and \(r\asymp\sqrt H\)
as in Section~\ref{sec:operator}. For neighborhood widths
\(0<u_1,u_2\le\sqrt H\), assume the upper covering bounds down to
the corresponding widths. We claim the norm is at most
\begin{equation}\label{eq:omega}
 C_\eta\,\omega^{-d/6} H^{\beta(d)-\eta}
              (u_1u_2/H^2)^{(1-d)/3}.
\end{equation}

\paragraph{The parameter cost.}
Take \(\phi_a(b)=b+F_0'(a)G_0(b)\). Define
the output \(m_a\) by averaging the two \(\phi_a\) values and
inverting, so \(2\phi_a(m_a)=\phi_a(b)+\phi_a(c)\). For \(D\le|b-c|<2D\), \(v_0=(b+c)/2\), we have
\[
 m_a-v_0=O(B_0D^2),\qquad
 \partial_a m_a=
 F_0''(a)\frac{(G_0(b)+G_0(c))/2-G_0(m_a)}{\phi_a'(m_a)}
       =O(\omega D^2),
\]
where the prime on \(\phi_a\) denotes the input derivative.
Both estimates follow by expanding about \(v_0\).
Use small fixed subrectangles so \(D\) is small. For each occupied patch
of length \(D\) take \(o\) in its intersection with the input interval. Set
\[
 \begin{aligned}
 v&=v_0-o,&
 z&=\frac{(G_0(b)+G_0(c))/2-G_0(o)-G_0'(o)v}{B_0D},\\
 \theta&=-\frac{F_0'(a)B_0D}{1+F_0'(a)G_0'(o)},&
 e&=\frac{\phi_a(m_a)-\phi_a(o)}{\phi_a'(o)} .
 \end{aligned}
\]
Then \(v=\theta z+e\) exactly, and \(e\) is uniformly bi-Lipschitz
in \(m_a\) for each fixed pin and patch.
With \(q=(b-c)/2\) of fixed sign,
\[
 |\partial_q z|=\frac{|G_0'(b)-G_0'(c)|}{2B_0D}\asymp1,
 \qquad |\partial_v z|\lesssim1 .
\]
The first derivative has fixed sign. Integrating along the segment
between two admissible pairs gives a uniformly Lipschitz inverse
for \((v,z)\), since the interval constraints and the ordered
separation constraints are convex. Also \(|\partial_b z|\lesssim1\)
at fixed \(c\). Thus for every slope in a sufficiently small fixed
interval about zero, \(\partial_b(v-\theta z)\ge1/4\). This interval
contains all actual slopes by our choice of subrectangles.
The ball and band argument of Lemma~\ref{lem:coordinates} applies
with uniform constants.

Since \(|\partial_a\theta|\asymp D\omega\), group the pins in
intervals of length \(l=r/(D\omega)\). Moving to a representative
changes \(m_a\) by \(O(rD)\). The preimage of a slope interval of
length \(t\ge r\) has length \(O(t/(D\omega))\), so it meets
\(O((t/r)^d)\) occupied groups by the covering bound at mesh \(l\).
If \(l\ge1\) use boundedly many groups and the bound
\(1\le l^d\) for each mass. For a fixed group and enlarged output bin there are boundedly
many possible patches, since \(m_a-v_0=O(D^2)\).
On each, \(\theta\) is fixed at the representative and \(e\) varies
by \(O(r)\). Conversely, at any pair only boundedly many groups
give the same mesh slope.

In \eqref{eq:Z} now take \(Z=l^d\sum_U g_{ij}\). The proof of
Lemma~\ref{lem:heavy} gives, with logarithms displayed,
\[
 W'M\gtrsim l^{-d} Z/\log(2/r),\qquad
 W'\lesssim yD^d,\qquad
 M\gtrsim\frac{\omega^d Z}{yr^d\log(2/r)}.
\]
By \eqref{eq:incidence},
\(|U|\gtrsim_\eta r^{-d+\eta}W'M^{3/2}\).
Using \(l^d G|U|\asymp Z\) and absorbing logarithms yields
\[
               G\sqrt Z\lesssim_\eta
      \omega^{-d/2} r^{3d/2-\eta}\sqrt y .
\]
This adds a factor \(\omega^{-d/2}\) to \eqref{eq:energy}.
The transposed estimate has the same cost. Multiplication and
the sixth root in \eqref{eq:graph} give \(\omega^{-d/6}\).
Widths below \(H\) are allowed here. In \eqref{eq:density}
one then has \(L_i=(H/u_i)^{1-d}>1\), which only increases the
permitted density. The proofs of Lemma~\ref{lem:graph} and
Corollary~\ref{cor:bilinear} use only the lower bound \(L_i\ge r/2\)
on these parameters. The Taylor remainder is uniform because the
rescaled phases have bounded derivatives. Replacing \(h,w_i\) by
\(H,u_i\) in \eqref{eq:finalnorm} proves \eqref{eq:omega}.

\paragraph{Summing near the zeros.}
Split the sets before taking neighborhoods. About each zero of
\(f''\) take intervals at dyadic distances \(X\ge\sqrt h\) on each
side and a central interval of length \(O(\sqrt h)\), assigned
\(X=\sqrt h\). Use \(X=1\) away from the zeros. Do the same for
\(g''\) at scale \(Y\). Write \(P=XY\), \(Q_w=w_1w_2/h^2\).
The two neighborhood lengths on such a pair of pieces are
\(O(X^d w_1^{1-d})\) and \(O(Y^d w_2^{1-d})\). Hence the
Hilbert--Schmidt bound is
\begin{equation}\label{eq:volcost}
       C h^{1/2-d} Q_w^{(1-d)/2} P^{d/2}.
\end{equation}
For \(P\le\sqrt h\) this suffices, since \(Q_w\le h^{-1/2}\) and
\[
 \frac d4-\frac{1-d}{2(2m+5)}\ge\beta_m-(1/2-d).
\]

Otherwise make the unitary changes \(x=x_0+Xa,\ y=y_0+Yb\).
The new parameter is \(H=h/P\). After removing one-variable terms,
the factors are
\[
 F_0(a)=\frac{f(x_0+Xa)-f(x_0)}X,\qquad
 G_0(b)=\frac{g(y_0+Yb)-g(y_0)}Y .
\]
Their second derivatives have comparable absolute values on
each respective piece, with \(A_0\gtrsim X^{m+1}\),
\(B_0\gtrsim Y^{m+1}\). The bounds persist on slightly enlarged
pieces, since the widths are \(o(X)\) and \(o(Y)\), respectively. The new widths \(u_1=w_1/X,\ u_2=w_2/Y\) satisfy
\(u_i\le\sqrt H\) since \(X,Y\ge\sqrt h\) and \(w_i\le h^{3/4}\).
The local covering hypotheses are invariant under this scaling,
and \(u_1u_2/H^2=P Q_w\). Thus \eqref{eq:omega} gives
\begin{equation}\label{eq:curvcost}
 C_\eta h^{\beta(d)-\eta}Q_w^{(1-d)/3}P^{-(2m-1)d/12}.
\end{equation}
Indeed the exponent of \(P\) before the \(\eta\)-loss is
\[
 -\beta(d)+(1-d)/3-(m+1)d/6=-(2m-1)d/12.
\]
Taking the geometric mean of \eqref{eq:volcost} and
\eqref{eq:curvcost} with weight \(6/(2m+5)\) on the latter
cancels \(P\) and gives \eqref{eq:finite}. The number of pairs
is \(O(\log^2(2/h))\), absorbed by taking \(\eta<\eps/2\).

Finally if \(d\ge1/2\) and some width exceeds \(h^{3/4}\), then
\(Q_w\ge h^{-1/4}\) and \(\beta_m\le\gamma_m/4\).
The unrestricted norm is \(O(1)\). Indeed the kernel of
\(T_hT_h^*\) is \(O_N(h^{-1}(1+|x-x'|/h)^{-N})\) by integration
by parts in \(y\), using the fixed sign and lower bound of the
mixed derivative. Schur's test finishes the proof.
\end{proof}

\subsection{Dependence on the order of vanishing}

At half dimension Theorem~\ref{thm:finite} gives
\(1/(4(2m+5))\) at width \(h\). The order \(1/m\) is necessary
when the exponent is to hold for all regularity constants.
We use the consecutive digits of Dyatlov and Jin
\cite[Proposition~3.17]{DJmaps} on a rectangle where the nonlinear
part of the phase is small.

\begin{proposition}\label{prop:example}
Fix \(m\ge1\) integral and \(\Theta(x,y)=xy+x^2y^{m+2}\).
Take a cutoff equal to one near zero and supported in a small
square about zero. For every \(\eta>0\) there are a fixed
\(1/2\)-regular set \(K\) and a sequence \(h\to0\) such that
\[
 \|\ind_{K(h)}T_h\ind_{K(h)}\|_{2\to2}
       \gtrsim_{\eta,m} h^{1/(4(m+2))+\eta}.
\]
\end{proposition}

\begin{proof}
Take a large integer \(L\), base \(B=L^2\) and digits \(0,\ldots,L-1\).
Let \(K\) consist of numbers in \([0,1]\) with such a base \(B\)
expansion. The uniform digit measure gives each level \(j\)
cylinder mass \(L^{-j}\) in a mesh interval of length \(B^{-j}\).
Comparing balls with these intervals at consecutive levels proves
regularity, with constants allowed to depend on \(B\).
Let \(D_n\) be the integers with these \(n\) digits, allowing
initial zeros. Put \(N=B^n\) and consider
\[
 A_n=(e^{2\pi\ii jk/N})_{j,k\in D_n}.
\]
We recall a short proof that
\(\|A_n\|\ge c^n\sqrt N\) for an absolute \(0<c<1\).
For \(n=1\) the submatrix on digits below \(L/4\) has real parts
bounded below by a positive constant. In \(A_{n+1}\) write the
indices as \(Bj+a,k+Nb\) with \(j,k\in D_n\) and single digits
\(a,b\). Removing the factor \(e^{2\pi\ii(a/B)(k/N)}\) leaves
\(A_n\otimes A_1\) up to ordering. The inverse factor has a power
series of separated multipliers with sum of products of sup norms
at most \(e^{2\pi}\). Thus
\(\|A_n\|\,\|A_1\|\le e^{2\pi}\|A_{n+1}\|\), giving the claim.

Let \(p\) tend to infinity through the integers and put
\[
 n=(m+1)p,\qquad R=B^{-p},\qquad h=R/(2\pi N).
\]
On the output side take intervals of length \(h\) starting at
\(j/N+l/(NB^p)\), \(j\in D_n,\ l\in D_p\). On the input side
take intervals of length \(h\) starting at \(Rk/N\), \(k\in D_n\).
The starting points belong to \(K\), the intervals on each side
are disjoint, and the cutoff equals one for large \(L\).
Write \(x=(j+u)/N,\ y=R(k+v)/N\), with \(u,v\) uniformly bounded.
Since \(NR^{m+1}=1\),
\[
 \frac{\Theta(x,y)}h-\frac{2\pi jk}{N}
   =2\pi\left(\frac jN v+u\frac kN+\frac{uv}N
                           +x^2(y/R)^{m+2}\right).
\]
Each term is a product of bounded functions of the separate
variables. Expanding the inverse exponential as above removes
this error at bounded cost in operator norm.
The resulting kernel is constant on the blocks indexed by \(j,k\).
Their respective side measures are \(L^p h\) and \(h\).
Testing on normalized block indicators gives a lower bound
for the original norm of
\[
 c_m h^{-1/2}\sqrt{L^p h^2}\,\|A_n\|
                 \gtrsim_m R^{1/4} c^n .
\]
As \(2\pi h=R^{m+2}\), choosing \(B\) large in terms of \(\eta\)
proves the proposition.
\end{proof}

\section*{Formalization}
The companion Lean~4 archive \texttt{jakobson-naud-lean4-v110.tar.gz} formalizes finite incidence, reciprocal-coordinate, energy, graph, and exponent-conversion steps from the proof, together with the word and recurrence identities. Its spectral conclusion assumes the analytic pole-finiteness estimate; the surface theorem, the fourth Schatten moment asymptotics, and the nonlinear phase extension remain analytic. See \texttt{SCOPE.md} inside the archive for the exact hypotheses and theorem map.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}